\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sharp Tsallis interval for Boolean summaries of arbitrary mean},pdfauthor={David LaPierre},
 pdfsubject={Information theory},pdfkeywords={Tsallis entropy, Boolean functions, noise stability, information theory}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape The sharp Tsallis interval for Boolean summaries\hfil\normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\wh}{\widehat}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{\vspace{-1.6em}The sharp Tsallis interval for Boolean\\summaries of arbitrary mean}
\author{David LaPierre\\[-1pt]
\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Independent fair bits are observed through independent bit noise.
We determine the positive orders $q$ for which
a single coordinate maximizes the drop in binary Tsallis entropy in
every dimension and at every noise level, with no constraint on the
output mean. The interval is $[1/2,\tau]$, where $\tau$ is the root in
$(5,6)$ of $(3/2)^{\tau-2}+(1/2)^{\tau-2}=4$.
We prove the remaining case $9/2<q\le\tau$, including the equality cases.
At moderate and high correlations we use an extra bit to apply the
balanced order-nine theorem, together with a finite polynomial
certificate. At small correlations a first-level rounding argument
and a fourth-order estimate control the two-bit obstruction at
the endpoint. We also quantify the losses from randomizing the
output and further processing the observation. The bound applies
to observations with independent posterior signs whose conditional
means are bounded in magnitude.
\end{abstract}

\section{The one-bit problem}

Let $X$ be uniform on $\{-1,1\}^n$, $n\ge1$. Given $X$, form $Y$ by
flipping its coordinates independently with probability $(1-\rho)/2$,
where $-1\le\rho\le1$. Write $T_\rho u(y)=\E[u(X)\mid Y=y]$.
For a Boolean indicator $b$ the information functional considered here is
\[
 I_q(b;\rho)=H_q(\E b)-\E H_q(T_\rho b),\qquad
 H_q(t)=\frac{1-t^q-(1-t)^q}{q-1}\quad(q>0,\ q\ne1).
\]
At $q=1$ use the continuous limit, the binary Shannon entropy in nats.
No restriction is imposed on $\E b$.

\begin{theorem}\label{thm:main}
Let $\tau=2+p$, where $3<p<4$ is the unique root in this interval of
\begin{equation}\label{eq:root}
             (3/2)^p+(1/2)^p=4 .
\end{equation}
The orders $q>0$ such that, for all $n,b,\rho$,
\begin{equation}\label{eq:main}
           I_q(b;\rho)\le H_q(1/2)-H_q((1-\abs\rho)/2)
\end{equation}
are exactly $1/2\le q\le\tau$. In this interval, when $0<|\rho|<1$,
equality holds precisely for $b(x)=(1\pm x_i)/2$. At $\rho=0$
all functions tie, and at $|\rho|=1$ exactly the balanced functions
attain equality.
\end{theorem}

The endpoint is $\tau=5.35814859847\ldots$. This proves
Ky's Conjecture~16.3~\cite{Ky} and Ky and Dang's
Conjecture~30~\cite{KD}. Both references identify the obstruction
from a two-bit subcube. Javanmard, Mirrokni and Woodruff~\cite{JMW}
asked the arbitrary-mean question at order $1/2$ and proved the
balanced order-nine theorem. Le~\cite{Le,LeH} proved the arbitrary-mean
half-order inequality. See also Ky~\cite{KyH} and the formal proof
by Roberts~\cite{Roberts}. The half-order theorem and interpolation give the range
$[1/2,9/2]$ with equality cases, even for functions into $[0,1]$,
as in~\cite{Le,LeH}. See also~\cite[Proposition~8 and pp.~29--30]{KD}. We use this range as an input. The assertion to
be proved is the entire remaining interval $(9/2,\tau]$.

\paragraph{The proof in outline.}
For $|\rho|\ge1/10$ one even polynomial of degree six dominates the
required comparison in the sense of concave composition. Adding a bit
to the even part of a Boolean sign gives a balanced sign and a useful
constraint on two noisy values. For smaller correlations the polynomial
itself fails close to sign mean $1/2$. We return to the exact endpoint
kernel there. The quadratic term is sharp for a two-bit subcube,
so we retain a contribution from higher odd Fourier levels and bound
the fourth-order error. The finite tests are specified in
Section~\ref{sec:checks}. Their numerical witnesses are in the
source of this article.

\subsection{Normalization and necessity}

Write $f=2b-1$, $m=\E f$, $U=T_r f$, $r=|\rho|$ and $z=r^2$.
Changing the sign of $f$ and reflecting the observations allow us
to assume $m\ge0$ and $\rho=r$. For $q\ne1$ put
\[
 \Phi_q(x)=\frac{(1+x)^q+(1-x)^q-2}{q-1},\qquad
 F(x)=\frac{\Phi_\tau(x)}{2\tau},\qquad
 H(x)=F''(x)=\frac{(1+x)^p+(1-x)^p}{2}.
\]
The same continuous convention applies to $\Phi_1$.
Then $I_q=2^{-q}(\E\Phi_q(U)-\Phi_q(m))$ and the right side
of~\eqref{eq:main} is $2^{-q}\Phi_q(r)$.
The cases $r=0,1$ follow from this formula and strict concavity of
$H_q$. We work henceforth with $0<r<1$.

We recall the obstructions to extending the interval.
In the Walsh expansion of $f$, the character $\prod_{i\in S}x_i$
has multiplier $r^{|S|}$ under $T_r$. For
$f=1-2\ind_{\{X_1=X_2=-1\}}$ we have $m=1/2$ and the sum of squares
of the linear coefficients is $1/2$. Taylor expansion at $m$ and at
zero therefore gives
\[
 \lim_{r\downarrow0}\frac{\E\Phi_q(U)-\Phi_q(m)}{\Phi_q(r)}
 =\frac{(3/2)^{q-2}+(1/2)^{q-2}}{4}.
\]
The numerator on the right is strictly increasing for $q\ge5$, by differentiation,
and crosses four between five and six. This also proves the uniqueness
in~\eqref{eq:root}.

For $0<q<1/2$ take majority on $2k+1$ bits, as in~\cite{JMW}.
For fixed $k$, conditional on the observation $x$, the probability
of an output change is $s(x)e+O_k(e^2)$, where $e=(1-r)/2$ and
$s(x)$ counts single flips changing the function. Its conditional
entropy, averaged over $x$, is
$e^q(\E s^q+o_k(1))/(1-q)$ as $e\downarrow0$.
The sensitivity is $k+1$ on the two central layers and zero elsewhere.
Thus
\[
 \E s^q=2^{-2k}\binom{2k+1}{k}(k+1)^q=O(k^{q-1/2}).
\]
Choose $k$ so this is below one, the corresponding value for a
coordinate, and then take $e$ sufficiently small. The two functions
are balanced, so majority has the larger entropy drop.

\section{Reduction to the endpoint}\label{sec:transfer}

For an even kernel $K$ vanishing at zero set
$\mathcal D_K=\E K(U)-K(m)-K(r)$. Our auxiliary polynomial is
\[
              P(x)=x^2/2+0.33x^4+0.006x^6 .
\]
All terminating decimals in inequalities denote exact rationals.

\begin{lemma}\label{lem:transfer}
If $A,B$ are even and continuous, strictly increasing on $[0,1]$,
zero at zero, and $J=B\circ A^{-1}$ is concave, then
$\mathcal D_A\le0$ implies $\mathcal D_B\le0$.
If $J$ is strictly concave, equality for $B$ requires $f$ to be
a signed coordinate.
\end{lemma}
\begin{proof}
Put $c=\min(A(1),A(m)+A(r))$. Jensen's inequality gives
$\E B(U)\le J(\E A(U))\le J(c)\le B(m)+B(r)$.
For the last step use $J(v)\ge vJ(c)/c$ for $v=A(m),A(r)$.
With strict concavity, $m>0$ gives strictness, including at the cap
where $A(m)+A(r)>A(1)$. At $m=0$ equality forces $|U|=r$
almost surely. Parseval gives
$\sum_{S\ne\varnothing}r^{2|S|}\wh f(S)^2=r^2$ while
$\sum_{S\ne\varnothing}\wh f(S)^2=1$.
Only level one can occur. Squaring the linear form shows that
every product of two different coefficients vanishes.
\end{proof}

\begin{lemma}\label{lem:compare}
Both $F\circ P^{-1}$ and, for $9/2<q<\tau$,
$\Phi_q\circ F^{-1}$ are strictly increasing and strictly concave
on their respective ranges.
\end{lemma}
\begin{proof}
Here is a common differential comparison. Define
\[
 \mathcal L_a u=(1-x^2)u''+2axu'-a(a+1)u,\qquad
 f_a=(1+x)^{a+1}-(1-x)^{a+1}.
\]
Then $\mathcal L_a f_a=0$ and $f_a$ is a positive multiple of
$\Phi_{a+2}'$ for $a\ge1$. If $u,v$ are positive on $(0,1)$
and vanish at zero with continuous first derivatives there, then
\[
 \left(\frac{u'v-v'u}{(1-x^2)^a}\right)'
  =\frac{(\mathcal L_a u)v-(\mathcal L_a v)u}{(1-x^2)^{a+1}} .
\]
Consequently a strictly positive numerator on the right makes
$v/u$ strictly decreasing. Applying the Cauchy mean value theorem on
adjacent intervals gives strict concavity of the primitive of $v$
as a function of the primitive of $u$. This also handles the ends
by continuity, since the two intermediate points are interior.

First take $u=P'$ and $v=f_p$. The bounds in
Section~\ref{sec:checks} give $3.358<p<3.3582$. For a shorter
check of this bracket use $272/81<p<947/282$. At the first
fraction the two terms of~\eqref{eq:root} are less than $3.90230$
and $0.09753$, respectively. At the second they exceed $3.90249$
and $0.09752$. These are integer comparisons after raising to the
respective denominators. Direct expansion gives
\[
 \mathcal L_p P'=x\big(A+Bx^2-Cx^4\big),\qquad
 \begin{aligned}
 A&=7.92-p(p-1)>0,\\
 B&=0.72-1.32(p-2)(p-3)>0.05,\\
 C&=0.036(4-p)(5-p)\in(0,0.05).
 \end{aligned}
\]
Thus the numerator is positive. Next take $u=f_p$ and $v=f_s$
for any $1\le s<p$. We have
\[
 \mathcal L_p f_s=(p-s)\big(2xf_s'-(p+s+1)f_s\big)<0,
\]
since $(s+1)f_s-2xf_s'$ equals
$(s+1)(1-x^2)((1+x)^{s-1}-(1-x)^{s-1})\ge0$.
This proves the second comparison, in fact for every
$3\le q<\tau$. The same argument compares any two orders
$3\le q<q'$ by taking $p=q'-2$ in this last step.

For completeness, if $2<q<3$, put $a=q-2$ and use $u=x$,
$v=f_a$. Then $\mathcal L_a u=a(1-a)x>0$, so $\Phi_q$ is
strictly concave as a function of $x^2$. At orders two and three
the score is proportional to $x^2$. Parseval gives
$\E U^2-m^2\le r^2(1-m^2)$, with equality in the desired bound
only for signed coordinates by the same level-one argument.
Lemma~\ref{lem:transfer} therefore recovers $[2,3]$ directly.
\end{proof}

It remains to show $\mathcal D_F\le0$ with the stated rigidity.
Wherever $\mathcal D_P\le0$, both conclusions follow immediately
from Lemmas~\ref{lem:transfer} and~\ref{lem:compare}.

\section{Adding one balanced bit}\label{sec:balanced}

Write $f=a+w$ with
\[
      a(x)=\frac{f(x)-f(-x)}2,\qquad
      w(x)=\frac{f(x)+f(-x)}2,\qquad
      y=T_rw,\quad D=T_ra,\quad d=|D|.
\]
The pair $(w,a)$ takes values $(\pm1,0)$ and $(0,\pm1)$.
The two values $y\pm D$ belong to $[-1,1]$, so $|y|+d\le1$.
In this section we use twice the normalization of $P$. Set
\[
 B(t)=t+0.66t^2+0.012t^3,\qquad
 g(t)=t+\tfrac72t^2+\tfrac73t^3+\tfrac14t^4 ,
\]
and for any polynomial $b$ define
\[
 M_b(u,v)=\tfrac12\bigl(b((u+v)^2)+b((u-v)^2)\bigr).
\]
Thus $B(x^2)=2P(x)$ and $2\E P(U)=\E M_B(y,d)$ by antipodal
symmetry. Put $G=M_g(d,ry)$.

\begin{lemma}\label{lem:inputs}
The three inequalities
\begin{equation}\label{eq:inputs}
 \E G\le g(z),\qquad
 \E(y^2-zyw)\le(1-z)m^2,\qquad
 \E\bigl[d(d-r(1-w^2))\bigr]\le0
\end{equation}
hold for every Boolean sign.
\end{lemma}
\begin{proof}
Let $\xi$ be an extra independent uniform sign. The sign
$a(X)+\xi w(X)$ is balanced and its noisy value on the larger cube
is $D+r\xi y$. Apply Javanmard, Mirrokni and Woodruff's balanced
order-nine theorem~\cite[Theorem~1.3]{JMW} to the indicator of its
positive set. Expanding the ninth powers and discarding the constant
and a positive multiplier gives $g$ and the first inequality.

In the second inequality the constant coefficient contributes
$(1-z)m^2$. Each positive even degree $k$ contributes its squared
Fourier mass times $r^k(r^k-r^2)\le0$. For the third use
$d(1-w^2)=|D|\,|a|\ge Da$ and the multipliers
$r^k(r^k-r)\le0$ on odd degrees.
\end{proof}

\begin{proposition}\label{prop:large}
For $1/10\le r<1$ one has $\mathcal D_P\le0$.
\end{proposition}
\begin{proof}
For fixed $m,r$ choose $\lambda,\kappa,\gamma\ge0$ and $\nu,\eta\in\R$.
Consider, pointwise on $w\in\{-1,0,1\}$ and $d\ge0$, $|y|+d\le1$,
\begin{align}
 \mathcal R={}&B(m^2)+B(z)-M_B(y,d) \nonumber\\
 &+\lambda[y^2-zyw-(1-z)m^2]+\kappa d[d-r(1-w^2)]\label{eq:R}\\
 &+\gamma[G-g(z)]+\nu(y-m)+\eta(w-m).\nonumber
\end{align}
Since $\E y=\E w=m$, Lemma~\ref{lem:inputs} gives
$\E\mathcal R\le-2\mathcal D_P$. We give choices for which
$\mathcal R\ge0$ throughout the domain.

\paragraph{Small mean or large correlation.}
If $m\le0.002$ or $r\ge0.875$, take
\[
 \lambda=4,\quad\gamma=0.021,\quad
 K=B'(z)-\gamma g'(z),\quad\kappa=2K,\quad
 \nu=0,\quad\eta=-0.8z(1-z).
\]
The part depending on $m$ is
\[
      m\bigl(0.8z(1-z)+(4z-3)m+0.66m^3+0.012m^5\bigr).
\]
It is nonnegative for $z\ge3/4$. Otherwise $m\le0.002$ and
$0.8z(1-z)\ge0.00792>3m$, since $z\ge0.01$.
In the remaining expression we may take $y\ge0$ and $w=0$ or $1$.
Indeed, for $w=\pm1$, both $-4zyw$ and $\eta w$ are minimized
at $w=1$ and $y=|y|$ for fixed $|y|$.

Write the two remaining expressions as
\begin{align*}
 R&=B(z)-M_B(y,d)+2Kd(d-r)+4y^2+\gamma(G-g(z)),\\
 R_1&=R+2Krd-4zy+\eta .
\end{align*}
The zero of $R(r,0,d)$ at $d=r$ is double by the choice of $K$.
Consequently
\[
 R_0(r,d)=\frac{R(r,0,d)}{(d-r)^2},\qquad
 J(r,y,d)=\frac{R(r,y,d)-(d-r)^2R_0(r,d)}{y^2}
\]
are polynomials, the second by evenness in $y$. The boundary tests in
Section~\ref{sec:checks} give $K>0$, $R_0>0$, $R_1\ge0$, and on each
subbox either $R\ge0$ or $J\ge0$. In the latter case
$R=(d-r)^2R_0+y^2J\ge0$ as well. This covers $m=0$ without a
separate equality argument.

\paragraph{Interior.}
On $0.002\le m\le1$, $0.1\le r\le0.875$, use the rational constants
from the certificate in Section~\ref{sec:checks}. Each parameter box
uses a single choice for all six combinations of $w$ and the sign of
$y$. The test gives $\mathcal R>0$ on each box, completing the proof.
\end{proof}

\section{Small correlations}\label{sec:small}

We now have $0<r\le1/10$. At $m=1/2$ the two-bit example has
first-level mass $1/2$. Since $P''(1/2)=2.00125>2P''(0)$,
$\mathcal D_P>0$ there for sufficiently small $r$. We first derive
a bound valid for either $P$ or $F$, then use $F$ near that mean.

\subsection{The loss in first-level mass}

Write $a_i=\E f(X)X_i$, $L=\sum_i a_i X_i$ and
$W=\sum_i a_i^2$. The odd part $a$ has linear projection $L$.
Since $|w|=w^2$, we have $W\le\E a^2=1-\E w^2\le1-m$.

\begin{lemma}\label{lem:round}
For $0.43\le m\le0.58$,
\[
                 W\le\Lambda=1-m-\tfrac15(m-1/2)_+ .
\]
\end{lemma}
\begin{proof}
Suppose $m\ge1/2$. Put $t=1-m$, $\delta=m-1/2$, and $D_0=t-W$.
If $D_0\ge1/50$, the claim follows from $\delta\le0.08$.
Otherwise $\E(a-L)^2\le D_0$. Since $a$ is integer-valued, independence
and $1-\cos v\le v^2/2$ give
\[
         \prod_i\cos(2\pi a_i)=\E\cos(2\pi(L-a))
                         \ge1-2\pi^2D_0>0.
\]
Round each $a_i$ to the nearest half-integer $c_i$. No tie is possible.
For $L_0=\sum_i c_i X_i$ and $Q=\E(L-L_0)^2$, the bound
$\cos v\le e^{-v^2/2}$ on $[0,\pi/2]$ gives
\[
 Q\le\frac{-\log(1-2\pi^2D_0)}{2\pi^2}
 \le\frac{D_0}{1-2\pi^2D_0}\le\tfrac53D_0.
\]
Here the cosine bound follows by integrating $\tan v\ge v$.
As $|a_i|\le2\Pr(f=-1)=t\le1/2$, the nonzero $c_i$ have
magnitude $1/2$ and occur in even number by the positive product.
Their count is less than four because
$\norm{L_0}_2\le\sqrt{1/2}+\sqrt{1/30}<1$.
It cannot be zero, since then $t=Q+D_0<0.054$ whereas $t\ge0.42$.
Thus there are two and $L_0$ takes values in $\{0,\pm1\}$.
The pointwise bound $L_0^2-a^2\le(L_0-a)^2$ and orthogonality give
\[
       \delta\le\tfrac12-\E a^2\le\E(L_0-a)^2
                = Q+\E(L-a)^2\le\tfrac83D_0 .
\]
This proves the required estimate.
\end{proof}

\subsection{Two scalar estimates}

Use $K=P$ or $F$ where specified. Write
\[
 e=\frac{K'(m+r)-K'(m-r)}{2r},\qquad
 N=\frac{K'(m+r)+K'(m-r)}2=K'(m)+z\theta .
\]
Only the polynomial $P$ will be evaluated outside $[-1,1]$.
For $\lambda\ge0$ with $2\lambda\le e$, put $v=u-m$ and define
\begin{equation}\label{eq:localR}
 S_{w,a}(u)=K(u)-K(m)-K(r)-ev^2
         +v[e(zw+ra)-N]+\lambda(v-ra)^2.
\end{equation}
The role of $\lambda$ is to keep track of odd mass above degree one.

\begin{lemma}\label{lem:penalty}
One has
\begin{equation}\label{eq:penalty}
 \mathcal D_K\le \E S_{w,a}(U)
          -\lambda z(1-z^2)(\E a^2-W).
\end{equation}
\end{lemma}
\begin{proof}
Let $Y_0=y-m$ and recall $D=T_ra$. By parity the cross terms
between $Y_0$ and $D$ vanish in expectation. Parseval gives
\begin{align*}
 \delta_o&=\E(raD-D^2)\ge0,\qquad
 \delta_e=\E(z(w-m)Y_0-Y_0^2)\ge0,\\
 \E D^2&\le zW+z^3(\E a^2-W),
\end{align*}
since higher odd degrees are at least three. The difference between
$\E S_{w,a}(U)$ and $\mathcal D_K$ is
\[
 (e-2\lambda)\delta_o+e\delta_e+\lambda\E Y_0^2+
                 \lambda(z\E a^2-\E D^2).
\]
The last term alone gives the claimed lower bound on the difference.
\end{proof}

For $b,c\ge0$ define
\[
 \mathcal B(x)=\tfrac12+b(1+2x+3x^2)
                +c(1+2x+3x^2+4x^3+5x^4),\quad
 K_0(x)=x^2/2+bx^4+cx^6 .
\]
If $K''\le K_0''$ between $x$ and $u$, with $|u|\le1$, then
\begin{equation}\label{eq:remainder}
 K(u)\le K(x)+K'(x)(u-x)+\mathcal B(|x|)(u-x)^2.
\end{equation}
Indeed apply convexity to $K_0-K$, then expand the divided
remainder of each monomial of $K_0$. For degree $j$ it is
$\sum_{i=0}^{j-2}(i+1)x^iu^{j-2-i}$, whose absolute value is
bounded by setting $x$ to $|x|$ and $u$ to one.

Suppose this bound applies at $x=m,m\pm r$ and
$e-\lambda>\mathcal B(m+r)$. Put
\[
 C=e-\lambda-\mathcal B(m)>0,\quad
 T=\tfrac12\bigl(K(m+r)+K(m-r)\bigr)-K(m),\qquad
 E_\pm=\frac{z^2(e\mp\theta)^2}{4C}.
\]
For $w=0$, $a=\pm1$, the derivative of~\eqref{eq:localR} in $u$
vanishes at $x=m+ar$. Thus~\eqref{eq:remainder} bounds $S_{0,a}(u)$
by its value at $x$. The average of the two stationary values is
$T-K(r)$. For $w=\pm1$, $a=0$, expansion at $m$ gives
$S_{\pm1,0}(u)\le-K(r)+z(\pm e-\theta)v-Cv^2\le E_\pm-K(r)$.

For some $s\in[0,(1-m)/2]$ the probabilities of $(w,a)=(1,0)$,
$(-1,0)$, $(0,1)$, $(0,-1)$ are $m+s,s,(1-m)/2-s,(1-m)/2-s$,
respectively. Thus $\E a^2=1-m-2s$. Using $W\le\Lambda$
in~\eqref{eq:penalty}, the resulting upper bound is affine in $s$.
Its endpoint values give $\mathcal D_K\le\max(L_0,L_1)$, where
\begin{align}
 L_0 &=(1-m)T+mE_+-K(r)
                  -\lambda z(1-z^2)(1-m-\Lambda),\label{eq:L0}\\
 L_1 &=\tfrac12\bigl((1+m)E_++(1-m)E_-\bigr)-K(r)
                  +\lambda z(1-z^2)\Lambda .\label{eq:L1}
\end{align}

\subsection{Away from the critical mean}\label{sec:away}

Take $K=K_0=P$, so $b=0.33,c=0.006$, and take $\lambda=0$.
Direct expansion yields
\begin{align*}
 e&=1+1.32(3m^2+z)+0.036(5m^4+10m^2z+z^2),\\
 \theta&=3.96m+0.36m^3+0.18mz,\qquad J=2P(r)/z=1+0.66z+0.012z^2,\\
 2T/z&=J+mA,\qquad A=3.96m+0.18m^3+0.18mz .
\end{align*}
On $[0,0.43]\times[0,0.1]$ and $[0.58,1]\times[0,0.1]$ in
$(m,r)$ the following three polynomials have strictly positive
Bernstein coefficients, as specified in Section~\ref{sec:checks}:
\begin{equation}\label{eq:away}
 \begin{gathered}
 e-\mathcal B(m+r),\\
 4CJ-z\bigl((1+m)(e-\theta)^2+(1-m)(e+\theta)^2\bigr),\\
 2C(J-(1-m)A)-z(e-\theta)^2 .
 \end{gathered}
\end{equation}
The first gives the required curvature condition. The second
equals $-8CL_1/z$, and the last, multiplied by $m$, equals
$-4CL_0/z$. This proves $\mathcal D_P\le0$, including at $m=0$.

\subsection{At the critical mean}

\begin{proposition}\label{prop:margin}
For $0.43\le m\le0.58$ and $0<r\le0.1$ one has
$\mathcal D_F\le-0.07r^4$.
\end{proposition}
\begin{proof}
Take $K=F$, $\lambda=0.1$, $\Lambda$ as in Lemma~\ref{lem:round},
$b=1/3$ and $c=1/150$. The comparison in Lemma~\ref{lem:compare} also
bounds the curvature. Indeed $\mathcal L_{p-1}H=0$ and for
$U=1+ax^2+bx^4$ we have
\[
 \mathcal L_{p-1}U=2a-p(p-1)+[12b-a(p-2)(p-3)]x^2-b(p-4)(p-5)x^4 .
\]
This is negative for $(a,b)=(3.93,0)$ and positive for $(4,0.2)$
on $[0,1]$, since $7.86<p(p-1)<8$, $(p-2)(p-3)<0.5$
and $(p-4)(p-5)<2$. Both functions have value one and derivative
zero at zero. The same differentiated quotient shows that $U/H$
decreases in the first case and increases in the second. Since
$H'\ge0$, differentiating $U=(U/H)H$ gives the derivative bounds
as well. By continuity, on $[0,1]$ we have
\begin{equation}\label{eq:H}
 \begin{aligned}
 1+3.93x^2&\le H(x)\le1+4x^2+0.2x^4=K_0''(x),\\
 3.93x&\le H'(x)/2\le4x+0.4x^3 .
 \end{aligned}
\end{equation}
By convexity, $e$, the average of $H$ over $[m-r,m+r]$, is at
least $H(m)$. The two degree-four tests of Section~\ref{sec:checks}
give
\[
        1+3.93m^2-0.1>
        \max\{\mathcal B(m+0.1),\mathcal B(m)+0.2\}.
\]
Thus $e>2\lambda$, the remainder bounds apply, and $C>0.2$.

On $[0,0.68]$ we have $0<H''<10$ and $0\le H'''<11$.
For the first, $H''$ is increasing and $p(p-1)<8$.
The average of $1.68^{p-2}$ and $0.32^{p-2}$ is bounded by
the average at exponent $1.4$, below $1.2$ by raising to fifth
powers. This average increases with exponent above one by convexity
and its values at zero and one. For the second use
$p(p-1)(p-2)2^{p-4}<3.36\cdot2.36\cdot1.36<11$.
Symmetric Taylor bounds give
\[
 H(m)\le e\le H(m)+10z/6,\qquad
 H'(m)/2\le\theta\le H'(m)/2+11z/24 .
\]
Together with~\eqref{eq:H} they imply $|e-\theta|<0.15$ and
$e+\theta<5.1$. Indeed the upper and lower bounds for $e-\theta$
can be taken as
\[
 (1-2m)^2+0.07m+0.2m^4+10z/6,\qquad
 (1-2m)^2-0.07m^2-0.4m^3-11z/24 .
\]

Let $h(m)=(1-m)H(m)$. By~\eqref{eq:root}, $h(1/2)=1$ and
\[
 0<h'(1/2)=\tfrac14p\bigl((3/2)^{p-1}-(1/2)^{p-1}\bigr)-2<0.03.
\]
Also $h''=(1-m)H''-2H'<0$ by~\eqref{eq:H} and $H''<10$.
Thus $h(m)\le1+0.03\delta$ for $\delta=(m-1/2)_+$.
Finally $T\le zH(m)/2+10z^2/24$ and
$F(r)\ge z/2+3.93z^2/12$. Substitution into
\eqref{eq:L0}--\eqref{eq:L1} gives
\begin{align*}
 L_0&\le (0.015-0.02(1-z^2))\delta z+
    \left(0.57\frac{10}{24}+0.58\frac{0.15^2}{0.8}
                         -\frac{3.93}{12}\right)z^2,\\
 L_1&\le\left(0.01\frac{5.1^2}{0.8}-\frac12+0.1\cdot0.57\right)z .
\end{align*}
Both are at most $-0.07z^2$ for $0<z\le0.01$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:main}]
Proposition~\ref{prop:large}, Section~\ref{sec:away} and
Proposition~\ref{prop:margin} cover all $m,r$.
Lemmas~\ref{lem:transfer} and~\ref{lem:compare} give the endpoint
and the remaining orders with the equality statement. Signed
coordinates give equality by substitution.
\end{proof}

\section{Consequences}

\paragraph{Detecting the threshold in dimension two.}
For $q\ge2$ and any fixed $0<\delta\le0.1$, the universal bound
for Boolean functions on just two bits and all $0<\rho<\delta$
holds exactly when $q\le\tau$. Indeed the small-correlation proof
gives sufficiency in every dimension, independently of the
order-nine input and the large-correlation certificate. Necessity
follows from the two-bit violation at arbitrarily small $\rho$.

\paragraph{The order of the critical gap.}
For the two-bit example in Section~1 the exponent four in
Proposition~\ref{prop:margin} is exact. Indeed $\E F(T_r f)$ is
analytic near $r=0$ because $T_0 f=1/2$ is in the interior of the
domain and the cube is finite. The function is even in $r$ by
reflection. The constant and quadratic terms of $\mathcal D_F$ vanish
by~\eqref{eq:root}. Hence $-\mathcal D_F=O(r^4)$, while
Proposition~\ref{prop:margin} gives the matching lower order.

\subsection{Randomization and further processing}

A randomized binary output is specified by its success probability
$b(x)\in[0,1]$, with the randomization independent of the observation
given $X$. We give a quantitative extension to such outputs.
For $1/2\le q\le\tau$ put
\[
 c_q=q\min(1,2^{3-q}),\quad
 D_q(r)=H_q(1/2)-H_q((1-r)/2),\quad
 d(x)=\min(b(x),1-b(x)).
\]
\begin{corollary}\label{cor:loss}
Let $Z$ be the binary symmetric observation with correlation
$0<r<1$. If $Y$ is obtained by any further random processing of
$Z$ alone, then
\begin{align*}
 &D_q(r)-\big[H_q(\E b)-\E H_q(\E[b(X)\mid Y])\big]\\
 &\qquad\ge\frac{c_q}{2}\Big(
  r^2\E[(T_r d)(Z)^2]+\E\operatorname{Var}((T_r b)(Z)\mid Y)
  \Big).
\end{align*}
In particular, the first term on the right is at least
$c_qr^2(\E d)^2/2$. Zero deficit requires a signed coordinate
indicator and is attained exactly when its corresponding noisy
sign can be recovered from $Y$ almost surely.
\end{corollary}
\begin{proof}
First take $Y=Z$ and discard the proposed penalty. If all $b(x)$
are multiples of $2^{-k}$, realize $b$ as the average over $k$
additional fair signs of an indicator on the enlarged cube.
Pass all signs through independent noise with correlation $r$.
Averaging the enlarged posterior over the extra noisy signs gives
$T_r b$. Concavity of $H_q$ and Theorem~\ref{thm:main} prove the
bound. Dyadic approximation and continuity give it for every $b$.

For $0<u<1$ we have
$-H_q''(u)=q(u^{q-2}+(1-u)^{q-2})\ge c_q$, also at $q=1$.
For $q\le2$ both powers are at least one. For $2<q\le3$ their
sum is at least one, and for $q>3$ use convexity at $1/2$.
Thus $H_q(u)+c_qu^2/2$ is concave on the closed interval.
Apply the just-proved bound to $b(x)+s d(x)$ with one more
independent fair sign $s$. Its mean is unchanged and its two
noisy values over $Z$ are $T_r b\pm rT_r d$. The strengthened
midpoint inequality gives the first penalty. Applying the same
concavity conditionally on $Y$ gives the second, by
$\E[b(X)\mid Y]=\E[(T_r b)(Z)\mid Y]$.
Zero deficit forces $d=0$ and equality in Theorem~\ref{thm:main}.
For a coordinate, zero conditional variance is exactly the stated
recovery condition, which also suffices.
\end{proof}

\subsection{Independent posterior signs}

\begin{corollary}\label{cor:channels}
Let $b$ take values in $[0,1]$, and let $Y$ be any observation of
the independent fair signs $X_i$.
Assume the $X_i$ are conditionally independent given $Y$, with
$v_i=\E[X_i\mid Y]$ satisfying $\abs{v_i}\le r$ almost surely for
all $i$, where $0<r<1$. For $1/2\le q\le\tau$,
\[
 H_q(\E b)-\E H_q(\E[b(X)\mid Y])
       \le H_q(1/2)-H_q((1-r)/2).
\]
Equality holds precisely for signed coordinate indicators on indices
with $\abs{v_i}=r$ almost surely.
\end{corollary}
\begin{proof}
We use a mixture of binary symmetric observations, related to the
randomized response comparison in~\cite[Section~3]{KOV}. Given $Y$,
draw independent signs $Z_i$ with means $v_i/r$. For each nonempty
set $S$, conditional independence gives
\[
 \E\prod_{i\in S}Z_i=r^{-\abs S}\E\prod_{i\in S}v_i
                   =r^{-\abs S}\E\prod_{i\in S}X_i=0.
\]
Thus $Z$ is uniform. Independently flip its bits with probability
$(1-r)/2$ to obtain $X'$. Given $Y$, the signs $X'_i$ are independent
with means $v_i$, so $X'$ and $X$ have the same conditional law.
The joint law just constructed factors as $X',Z,Y$ in Markov order
because $X'$ is sampled from $Z$ alone. The uniform prior makes the
channel from $X'$ back to $Z$ binary symmetric with correlation $r$.
Corollary~\ref{cor:loss} proves the bound and both penalties under
this coupling. Equality requires a signed coordinate. For such a coordinate the conditional
entropy is $H_q((1+\abs{v_i})/2)$, strictly decreasing in $\abs{v_i}$.
\end{proof}

This includes separate conditionally independent observation channels
with arbitrary output alphabets. For independent flips the optimal
coordinates maximize $\abs{\rho_i}$ when the maximum is in $(0,1)$.
The mean bounds alone do not suffice. Revealing $X_1X_2$ leaves
both posterior means zero but reveals the corresponding parity bit.

\section{Specification of the finite checks}\label{sec:checks}

The details below describe the computations with rational arithmetic.
Only the interior test requires stored witnesses. For that test the
source file \texttt{main.tex} contains six trees of integers in
comment lines beginning with \texttt{\% W}, following the bibliography.
The data determine the choices of multipliers in~\eqref{eq:R}.
The method used to find them is immaterial to verification.

\subsection{Basis and subdivision}

Map $[a,b]$ affinely to $[0,1]$, and use the degree-$N$ Bernstein
basis $\binom Ni t^i(1-t)^{N-i}$. For $j\le N$ the coefficient of
the monomial $x^j$ at index $i$ is
\begin{equation}\label{eq:basis}
 \sum_{k=0}^{\min(i,j)}
       \binom jk a^{j-k}(b-a)^k\binom ik\big/\binom Nk .
\end{equation}
This follows by expanding $(a+(b-a)t)^j$ and using the binomial
theorem to express $t^k$ in this basis. Use one such transformation
in each variable. Since the basis functions are nonnegative and sum
to one, a lower bound for every coefficient bounds the polynomial.

For a coefficient vector $(c_0,\ldots,c_N)$, the left half of a
midpoint subdivision has entries
$2^{-i}\sum_{j=0}^i\binom ij c_j$. For the right half reverse the
vector, do the left operation and reverse the result. This is the same
basis change on the two half intervals, as is seen by substitution.
Retain a common positive scale across all terms being added. In each
recursive test below, stop at a passing box. On failure split along the
next indicated axis, cycling in order starting with the first axis,
and require both children to pass. Treat an unresolved box at depth
42 as failure.

\subsection{Single-variable constants and small correlations}

To bound $x^{a/b}$, for positive rational $x$ and positive integers
$a,b$, use $j/10^7$ and $(j+1)/10^7$, where $j$ is the largest
integer with $j^b\le10^{7b}x^a$. Put $p_-=3.358$, $p_+=3.3582$.
Check that the left side of~\eqref{eq:root} lies below four at
$p_-$ and above four at $p_+$. Evaluate the bounds for $h'(1/2)$
using the two endpoints, since $p((3/2)^{p-1}-(1/2)^{p-1})$
increases there. Use $p_+$ for the upper bounds on $H(1)=2^{p-1}$,
$H'(1)=p2^{p-2}$ and $h_1$, and $p_-$ for the
lower bound on $h_1$. The comparison at $0.68$ uses
$1.68^7<2.1^5$ and $0.32^7<0.3^5$.

For each polynomial in~\eqref{eq:away} use degrees $(9,10)$ in
$(m,r)$ on each of the two rectangles stated there. Use degree four
on $[0.43,0.58]$ for the differences
$1+3.93m^2-0.1-\mathcal B(m+0.1)$ and
$1+3.93m^2-0.3-\mathcal B(m)$ with the parameters of
Proposition~\ref{prop:margin}. All eight coefficient arrays are
strictly positive without subdivision.

\subsection{The boundary tests of Proposition~\ref{prop:large}}

Test $K$ on $[0.1,1]$ in $r$ and $R_0$ on $[0.1,1]\times[0,1]$
in $(r,d)$. For $R_1$ and the alternative $R,J$, put $d=s(1-y)$
and use $[0.1,1]\times[0,1]^2$ in $(r,y,s)$.
Expand the polynomial quotients before testing. For example with
$E=B-\gamma g$ and $t=d^2$ one has
\[
 R_0=K-(d+r)^2\frac{E(t)-E(z)-K(t-z)}{(t-z)^2},
\]
where the quotient is evaluated by polynomial division.
Use the actual degree in each variable of each resulting polynomial
and cycle the axes in the order displayed. For the final test, accept
a box when either one of the two arrays is entrywise nonnegative.
The terminal counts are as follows.
\[
 \begin{array}{lrrrr}
 \text{Test}&K>0&R_0>0&R_1\ge0&R\ge0\ \text{or}\ J\ge0\\ \hline
 \text{Boxes}&1&1&7&31
 \end{array}
\]

\subsection{Interior of the balanced comparison}

Each of the six roots in Table~\ref{tab:roots} has a tree written in
preorder. A line \texttt{\% W M} or \texttt{\% W R} directs a midpoint
split of the current $m$ or $r$ interval, respectively. Read the
lower child first, then the upper. A line \texttt{\% W} followed by
five integers gives $10^{11}(\lambda,\kappa,\gamma,\nu,\eta)$
at a leaf. Require the first three integers to be nonnegative. The
next tree starts when the current one is complete. This procedure
also verifies coverage, since both halves of each split are required.
\begin{table}[ht]
\centering
\caption{Parameter rectangles and counts in the interior test.}
\label{tab:roots}
\smallskip
\begin{tabular}{ccrr}
\hline
$1000r$ & $1000m$ & Leaves & Terminal tests\\
\hline
$[100,150]$ & $[2,250]$    & 21  & 4,469\\
$[100,150]$ & $[250,500]$  & 109 & 32,844\\
$[100,150]$ & $[500,1000]$ & 94  & 30,128\\
$[150,225]$ & $[2,1000]$   & 80  & 20,483\\
$[225,400]$ & $[2,1000]$   & 65  & 13,979\\
$[400,875]$ & $[2,1000]$   & 20  & 2,860\\
\hline
 & Total & 389 & 104,763\\
\hline
\end{tabular}
\end{table}

For each leaf and each of the six choices
$(w,\sigma)\in\{-1,0,1\}\times\{-1,1\}$, put $y=\sigma u$,
$d=s(1-u)$ with $0\le u,s\le1$. Split~\eqref{eq:R} into
\begin{align*}
 U_0(r,m)&=B(m^2)+B(z)-\lambda(1-z)m^2-\gamma g(z)-(\nu+\eta)m,\\
 V_0(r,u,s)&=-M_B(u,d)+\lambda(u^2-zu\sigma w)+\kappa d[d-r(1-w^2)]\\
           &\hspace{12mm}+\gamma M_g(d,ru)+\nu\sigma u+\eta w .
\end{align*}
Use degrees $(8,6)$ for $U_0$ and $(8,8,8)$ for $V_0$.
Write their Bernstein coefficients as $U_{ij}$ and $V_{ikl}$, with
the same $r$ interval and index $i$. For each $0\le i\le8$, test
strict positivity of the polynomial in $u,s$ with coefficient array
\[
                       V_{ikl}+\min_{0\le j\le6} U_{ij}.
\]
Cycle $u,s$ in that order. This works because for fixed $i$ the
$m$ basis gives a convex combination bounded below by the indicated
minimum. Recombining with the $r$ basis proves positivity on the
whole box. The terminal counts in Table~\ref{tab:roots} include
the nine $r$ indices and six sign choices at each leaf.

There are two ways to shorten a replay. For fixed $w$ the only
sign-dependent term is $\sigma u(\nu-\lambda wr^2)$. If its
coefficient has one sign at both endpoints of the $r$ interval,
it keeps that sign throughout, so it suffices to use the smaller
of the two choices. If $\gamma=0$, both arrays can instead use degree
six in $r$, and $V_0$ can use degree six in both $u,s$. These
shortcuts are optional. The counts above use the full tests.

\section*{Verification and authorship}
The \href{https://github.com/Hatsuwr/tsallis-boolean-summaries/releases/tag/v1.1.0}{companion release (v1.1.0)}
contains the Lean~4.37.1 proof and a separate exact Python checker.
In Lean, \texttt{Tsallis.Indicator.main} proves Theorem~\ref{thm:main}
from two explicit hypotheses, the arbitrary-mean order-$1/2$ theorem
with its interior equality cases~\cite{Roberts} and the balanced
order-nine inequality~\cite{JMW}. The release includes their statements
and proves the changes of convention. The two upstream proofs are
external. Lean checks all six trees by \texttt{native\_decide}, which
relies on compiled evaluation. The extensions in Section~5 have written
proofs.

David LaPierre directed the research. ChatGPT Pro, Codex and the Dot
agents developed and checked the arguments through Nousphere. Codex
prepared the manuscript and formalization. Gemini suggested a channel
extension and reported replaying numerical checks on an earlier draft.
No independent complete human verification is claimed.

\end{document}